\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\conv}{conv}
\newcommand{\R}{\mathbb R}
\newcommand{\cE}{\mathcal E}
\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\ddir}{\rho}
\newcommand{\abs}[1]{\lvert #1\rvert}

\title{Sharp second-order Hausdorff stability\\ in P\'al's inequality}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Among planar convex bodies of minimum width one, the equilateral
triangle minimizes area. We determine the least area excess at prescribed
Hausdorff distance $\delta$ from the family of equilateral triangles of
altitude one. As $\delta\downarrow0$, this excess is
\[
  \frac{2}{3\sqrt3}\,\delta+\frac{64}{9\sqrt3}\,\delta^2+O(\delta^3).
\]
A family of kites of minimum width one realizes every sufficiently small
positive distance and attains the infimum up to $O(\delta^3)$.
For bodies within $O(\delta^2)$ of the infimum, we show that all but
$O(\delta^2)$ of the area outside a maximum-area inscribed triangle
lies beyond a single side. Widths in two pairs of directions close to
the normal of that side then control both the location of the deepest
points and the area of the resulting cap.
\end{abstract}

\section{Introduction}

P\'al's inequality \cite{Pal1921} states that a planar convex body $K$
of minimum width one has area at least $1/\sqrt3$, with equality precisely
for equilateral triangles. How much additional area is required if the
Hausdorff distance to the closest such triangle is prescribed?

Let $\ell=1/\sqrt3$ and let $\cE$ be the family of all filled equilateral
triangles of altitude one. Each has side length $2\ell$ and area $\ell$.
A convex body is a compact convex subset of $\R^2$ with nonempty interior.
We write $\abs K$ for its area and use the support function and minimum width
\[
 h_K(v)=\max_{x\in K}v\cdot x,\qquad
 w(K)=\min_{\abs v=1}\bigl(h_K(v)+h_K(-v)\bigr).
\]
For nonempty compact sets $A,B$, let
\[
 \ddir(A,B)=\max_{x\in A}\dist(x,B),\qquad
 \dH(A,B)=\max\{\ddir(A,B),\ddir(B,A)\}.
\]
Define
\[
 d(K)=\min_{T\in\cE}\dH(K,T),\qquad
 F(\delta)=\inf_{\substack{w(K)=1\\ d(K)=\delta}}(\abs K-\ell).
\]
The minimum in $d(K)$ allows arbitrary translations and rotations.

Lucardesi and Zucco \cite[Theorem~1.2 and Remark~1.4]{LucardesiZucco}
proved the global estimate
\[
 \abs K-\ell\ge \frac{1}{25\sqrt5}\,d(K)\qquad (w(K)=1).
\]
They observed that the constant is nonoptimal and used isosceles
triangles to show that the exponent one is sharp
\cite[Section~6]{LucardesiZucco}. For the related problem of ball
convex bodies in planes of constant curvature, Fodor and Sagmeister
\cite[Theorem~1.2 and Corollary~5.4]{FodorSagmeister} established
stability of optimal order. Here we determine the sharp local linear
coefficient in the Euclidean problem and the next term in the expansion.

For small $t>0$, set
\begin{equation}\label{eq:kite-data}
 H=1-t,\qquad L_0(t)=\frac{H}{\sqrt{4H^2-1}},\qquad
 (H+m)^2=1+\frac{m^2}{L_0(t)^2},
\end{equation}
where $m=m(t)$ is the positive solution tending to zero. Consider the kite
\begin{equation}\label{eq:kite}
 K(t)=\conv\bigl\{(-L_0(t),0),(L_0(t),0),(0,H),(0,-m)\bigr\}.
\end{equation}

\begin{theorem}\label{thm:main}
For every sufficiently small $\delta>0$ the class defining $F(\delta)$
is nonempty, and as $\delta\downarrow0$,
\begin{equation}\label{eq:profile}
 F(\delta)=\frac{2\delta}{3\sqrt3}
          +\frac{64\delta^2}{9\sqrt3}+O(\delta^3).
\end{equation}
There is an absolute constant $C_*>0$ such that for each such $\delta$
one can choose $t>0$ with $w(K(t))=1$, $d(K(t))=\delta$, and
\[
 0\le \abs{K(t)}-\ell-F(\delta)\le C_*\delta^3.
\]
\end{theorem}

Two effects contribute to the quadratic term. To describe them, inscribe
a triangle $P$ of maximum area in $K$. Its sides cut off three caps.
In Sections~\ref{sec:geometry} and~\ref{sec:local} we compare the first
variations of area and distance. Lemma~\ref{lem:linear} improves the
distance bound by a fixed multiple of the sum of the two smaller cap
heights. For bodies
satisfying \eqref{eq:small} this forces both heights to be
$O(\delta^2)$. Write $1-t$ for
the altitude over the remaining side, $2L$ for its length, and $b$ for
the height of its cap. Then $t=2\delta+O(\delta^2)$ and $b=t+O(t^2)$.

The width in the direction normal to this side gives only $b\ge t$.
In Section~\ref{sec:cap} we tilt the normal in both directions and
obtain a lower bound of $L(t+3t^2/2-O(t^3))$ for the cap area.
The same argument locates the deepest points well enough to improve
the distance bound from $b/2$ to $b/2-t^2/6+O(t^3)$ in
Section~\ref{sec:lower}. Finally, in Section~\ref{sec:kites} we show
that for the kites even an optimally rotated comparison triangle gives
this distance through second order.

\section{A maximum-area inscribed triangle}\label{sec:geometry}

\subsection{Distance and support functions}

A closest triangle exists since the rotations form a compact set and
the translations are bounded on each bounded sublevel set of the
distance to $K$. The triangle inequality gives
\begin{equation}\label{eq:lipschitz}
 \abs{d(K)-d(K')}\le \dH(K,K').
\end{equation}
For nonempty compact convex sets we will use
\begin{equation}\label{eq:directed}
 \ddir(A,B)=\max\left\{0,\max_{\abs n=1}
             \bigl(h_A(n)-h_B(n)\bigr)\right\}.
\end{equation}
Indeed, every support difference is at most $\ddir(A,B)$. Conversely,
if $x\in A\setminus B$ and $p$ is its nearest point in $B$, minimizing
the distance along each segment $[p,z]$ with $z\in B$ gives
$(x-p)\cdot(z-p)\le0$. For $n=(x-p)/\abs{x-p}$ we obtain
$h_A(n)-h_B(n)\ge\abs{x-p}$. We also use the convexity of
$x\mapsto\dist(x,B)$, which follows by taking convex combinations of
nearest points. In particular, a distance bound on the vertices of a
polygon extends to its convex hull.

\subsection{Cap heights and an outer polygon}

Choose $W_1,W_2,W_3\in K$ so that the triangle $P$ with these vertices
has maximum area. Such a choice exists by compactness, and $\abs P>0$.
Let $\lambda_i$ be the affine barycentric coordinate at $W_i$, and
let $h_i$ be the altitude from $W_i$. Put
\begin{equation}\label{eq:parameters}
 b_i=-h_i\min_K\lambda_i,\qquad
 a_i=1-h_i,\qquad r_i=b_i-a_i,\qquad c_i=b_i/h_i .
\end{equation}
Thus $b_i$ measures the depth of $K$ beyond the side opposite $W_i$.
Replacing $W_i$ by $x\in K$ multiplies the area by $\abs{\lambda_i(x)}$,
since $h_i\lambda_i(x)$ is signed distance to the line of that side.
Maximality gives $\abs{\lambda_i}\le1$ on $K$. In particular
$0\le c_i\le1$, and the width normal to this side is $h_i+b_i=1+r_i$.
Hence $r_i\ge0$ whenever $w(K)=1$.

At most one barycentric coordinate is negative, since the three sum
to one and none exceeds one. Consequently $P$ and the caps
$K_i=K\cap\{\lambda_i\le0\}$ cover $K$ with pairwise intersections of
area zero. Each cap contains the triangle joining a deepest point of
the cap to its base. Writing $A_i=\abs{K_i}$, we have
\begin{equation}\label{eq:areas}
 \abs K=\abs P+\sum_i A_i,\qquad A_i\ge \abs P c_i.
\end{equation}

We will also use an outer bound for each cap. For
$\{i,j,k\}=\{1,2,3\}$ define
\begin{equation}\label{eq:outer}
 Y_{ij}=W_j+c_i(W_k-W_i).
\end{equation}
Then $K_i\subset\conv\{W_j,W_k,Y_{ij},Y_{ik}\}$. Indeed, on the line
$\lambda_i=-c$ with $0\le c\le c_i$ the other two coordinates sum to
$1+c$ and are at most one. The endpoints of the allowed segment have
$(\lambda_j,\lambda_k)=(1,c)$ and $(c,1)$. As $c$ increases from zero
to $c_i$, these endpoints run along $[W_j,Y_{ij}]$ and $[W_k,Y_{ik}]$.

\subsection{Uniform estimates near the equilateral triangle}

Set
\[
 B=\sum_i b_i,\qquad R=\sum_i r_i,\qquad S=B+R.
\]
For $w(K)=1$ we have $\sum_i\abs{a_i}\le S$. Moreover $S\to0$
uniformly as $d(K)\to0$, over all choices of $P$. To see this, move
a closest triangle to a fixed $E\in\cE$. Along any sequence with
$d(K)\to0$, the vertices of $P$ stay bounded, so we can pass to a
subsequence on which they converge to points of $E$. Each vertex of
$E$ is within $d(K)$ of a point of $K$. Comparing $P$ with the
triangle on these three points shows that its limit has area at least
$\abs E$. Every proper closed convex subset of $E$ misses a relatively
open piece of positive area. Thus the limit is $E$, up to labelling.
It follows that $h_i\to1$ and $b_i\to0$, the latter by uniform
convergence of the barycentric functions on bounded sets.

Near $(1,1,1)$ the altitudes determine a triangle up to isometry, with
smooth dependence on the data. In fact, construct a triangle with side
lengths $1/h_i$, with one side horizontal and centred at the origin
and the third vertex above it. Subtracting the squared distances to the
base endpoints gives the horizontal coordinate of this vertex, and a
positive square root gives its height. If the area is $J$, the altitudes
are $2Jh_i$. A dilation by $1/(2J)$ gives the required triangle.
Uniqueness follows since side lengths are proportional to reciprocal
altitudes.

Let $G(h_1,h_2,h_3)=\abs P/\ell$. This smooth symmetric function is
homogeneous of degree two and $G(1,1,1)=1$, so each first derivative
there is $2/3$. Define the normalized area excess and the surplus in
the cap area bounds by
\[
 C(K)=\frac{\abs K}{\ell}-1,\qquad
 U=\frac1\ell\sum_i(A_i-\abs P c_i)\ge0.
\]
Since $G=1-\frac23\sum_i a_i+O(S^2)$ and $\sum_i c_i=B+O(S^2)$,
equation~\eqref{eq:areas} gives
\begin{equation}\label{eq:excess}
 C(K)=G\Bigl(1+\sum_i c_i\Bigr)-1+U
     =\frac13 B+\frac23 R+U+O(S^2).
\end{equation}
All error estimates below are uniform in the body, the choice of
maximum-area triangle and the support points used in the argument.
In a lower bound, $-O(s^k)$ denotes a loss bounded by a constant
times $s^k$ for small $s>0$.

\section{Concentration along one side}\label{sec:local}

The main point of the next estimate is the strict improvement over
$B/2$ when the cap heights are spread over several sides. We construct
a placement of $K$ by superposing the first variations corresponding
to changes in individual altitudes.

\begin{lemma}\label{lem:linear}
There are absolute constants $\eta>0$ and $0<D<1$ such that, for
$w(K)=1$ and $d(K)$ sufficiently small,
\begin{equation}\label{eq:linear}
 d(K)\le \frac12 B-\eta\bigl(B-\max_i b_i\bigr)+D R+O(S^2).
\end{equation}
\end{lemma}

\begin{proof}
Let $V_1,V_2,V_3$ be the vertices of $E$. For each $i$, take an
orthonormal coordinate system with $V_i=(0,1)$ and the two other
vertices at $(\pm\ell,0)$. In this system define
\[
 D_i(i)=(0,-1/2),\qquad D_i(j)=(\pm\ell/3,1/2)
     \quad\text{if }V_j=(\pm\ell,0).
\]
We regard these as vectors in the common plane. They are the velocities
at $s=0$ of the vertices
\[
 (0,1-s/2),\qquad (\pm L_0(s),s/2),
\]
since $L_0'(0)=\ell/3$. The altitude from the top is $1-s$, and the
other two altitudes equal
\[
 \frac{2L_0(s)(1-s)}{\sqrt{L_0(s)^2+(1-s)^2}}=1.
\]
Taylor expansion of the altitudes as functions of the vertices shows
that the triangle on $V_j+\sum_i a_iD_i(j)$ has altitudes
$h_i+O(S^2)$. Place this triangle and $P$ with corresponding horizontal
bases as in Section~\ref{sec:geometry}. Their corresponding vertices
then differ by $O(S^2)$ by smooth dependence on the altitudes.
Undoing the placement of the first triangle gives a position of $K$
in which
\begin{equation}\label{eq:move}
 W_j=V_j+\sum_i a_iD_i(j)+O(S^2).
\end{equation}

Write $N_j=\{n\in\R^2:\abs n=1,\ n\cdot V_j=h_E(n)\}$.
For $\ddir(E,K)$ use \eqref{eq:directed}, choosing for each $n$
an index $j$ with $n\in N_j$ and using $h_K(n)\ge n\cdot W_j$.
For $\ddir(K,E)$ it suffices to bound the distances of $W_j$ and
$Y_{ij}$ to $E$. Each such point $x$ is $V_j+O(S)$. If $x\notin E$,
its nearest point on $E$ is within $O(S)$ of $V_j$, hence is $V_j$
or lies on an incident side. The outward unit normal $n$ from that
point to $x$ belongs to $N_j$, so $\dist(x,E)=n\cdot(x-V_j)$.

In \eqref{eq:move} use $a_i=b_i-r_i$. The contribution from the $r_i$
has norm at most $DR$, where
\[
 D=\max_{i,j}\abs{D_i(j)}=\sqrt{1/4+\ell^2/9}<1.
\]
Also $Y_{ij}-W_j=b_i(V_k-V_i)+O(S^2)$. Thus, besides zero, the
quantities bounding the two directed distances have the form
$\sum_i b_i f_i+DR+O(S^2)$. For a fixed $j$ and $n\in N_j$ the
coefficient triples are as follows.
\begin{itemize}
\item For $\ddir(E,K)$ take $f_i=-n\cdot D_i(j)$ for all $i$.
\item For $\ddir(K,E)$ take $f_i=n\cdot D_i(j)$ for all $i$.
When testing $Y_{ij}$, add $n\cdot(V_k-V_i)$ to the single coefficient
$f_i$.
\end{itemize}

We claim that each coefficient is at most $1/2$ and at most one
coefficient in a triple can equal $1/2$. For $i=j$, the outward radial
direction from the centroid to $V_j$ makes an angle at most $\pi/3$
with $n$. Thus $n\cdot D_j(j)<0$, and its negative reaches $1/2$
only in the radial direction. For $i\ne j$ choose the horizontal axis
in the frame of $i$ so that $V_j=(\ell,0)$. Then
$n=(\cos\theta,\sin\theta)$ with $-\pi/2\le\theta\le\pi/6$.
The function
\[
 n\cdot D_i(j)=\frac{\ell}{3}\cos\theta+\frac12\sin\theta
\]
has positive derivative throughout this interval and increases from
$-1/2$ to $5/12$. The coefficient for the point $Y_{ij}$ is
\[
 n\cdot\bigl(D_i(j)+V_k-V_i\bigr)
     =-\frac{2\ell}{3}\cos\theta-\frac12\sin\theta\le\frac12.
\]
Both this coefficient and $-n\cdot D_i(j)$ reach $1/2$ only at
$\theta=-\pi/2$, the outward normal to the side opposite $i$.
The two incident side normals and the radial direction at $V_j$
are distinct, proving the claim.

The arcs $N_j$ are compact and the list of triples is finite for
each $j,n$. By continuity the second largest coefficient is uniformly
at most $1/2-\eta$ for some $0<\eta<1/2$. If $f_s$ is largest, then
\[
 \sum_i b_i f_i
 \le \frac12 b_s+\left(\frac12-\eta\right)(B-b_s)
 \le \frac12 B-\eta\bigl(B-\max_i b_i\bigr).
\]
This bound is nonnegative, so it covers zero distances as well.
Taking the maximum over the two directions of comparison proves
\eqref{eq:linear}.
\end{proof}

For the lower bound in Theorem~\ref{thm:main} we may now restrict
attention to bodies satisfying
\begin{equation}\label{eq:small}
 w(K)=1,\qquad d(K)=\delta,\qquad
 C(K)\le\frac23\delta+10\delta^2 .
\end{equation}
Indeed, $10>64/9$. The argument below works with any fixed larger
constant in place of $10$, with the implied constants then depending
on that choice.

\begin{proposition}\label{prop:local}
Suppose \eqref{eq:small} holds and $\delta>0$ is sufficiently small.
Label the vertices so that $b_1=\max_i b_i$, and set $b=b_1$ and
$t=a_1=b-r_1$. Then
\begin{align}
 t&=2\delta+O(\delta^2)>0,\qquad b=t+O(t^2),\label{eq:scale}\\
 U+R+b_2+b_3&=O(t^2),\qquad \abs{a_2}+\abs{a_3}=O(t^2).
 \label{eq:smallcaps}
\end{align}
\end{proposition}

\begin{proof}
Since $S\to0$ uniformly, for small $\delta$ the remainder in
\eqref{eq:excess} is at most $S/6$ in absolute value. Thus
$C(K)\ge S/6+U$ and $S=O(\delta)$. Subtracting two thirds of
\eqref{eq:linear} from \eqref{eq:excess} gives
\[
 U+\frac23(1-D)R+\frac23\eta(B-b)
 \le C(K)-\frac23\delta+O(\delta^2)=O(\delta^2),
\]
where the upper bound follows from \eqref{eq:small} and the left side
is nonnegative. It follows that $U,R,B-b$ are each $O(\delta^2)$.
Now \eqref{eq:linear} implies $\delta\le B/2+O(\delta^2)$, whereas
\eqref{eq:excess} and \eqref{eq:small} give
$B/3\le 2\delta/3+O(\delta^2)$. Hence $B=2\delta+O(\delta^2)$.
Using $a_i=b_i-r_i$ from \eqref{eq:parameters} proves both assertions.
In particular, $A_2+A_3\le\abs P(c_2+c_3)+\ell U=O(\delta^2)$.
\end{proof}

\section{Tilted widths and the area of the largest cap}\label{sec:cap}

Assume \eqref{eq:small} and use the labelling of
Proposition~\ref{prop:local}. Place $P$ with top vertex $W_1=(q,H)$,
where $H=1-t$, and base vertices $B_\pm=(\pm L,0)$. Comparing its
altitudes with $(1-t,1,1)$ and using \eqref{eq:smallcaps} gives
\begin{equation}\label{eq:base}
 \begin{aligned}
 q&=O(t^2),\qquad L=L_0(t)+O(t^2),\\
 L_0(t)&=\ell\left(1+\frac t3+\frac{2t^2}{3}\right)+O(t^3).
 \end{aligned}
\end{equation}
The last expansion follows from \eqref{eq:kite-data}. Write
$X=x/L$ and $z=-y$, so that positive $z$ measures depth below the base.

By \eqref{eq:outer}, $K_1$ is contained in the convex hull of the base
and the two points
\begin{equation}\label{eq:ends}
 \left(\pm L(1-b/H)-(b/H)q,-b\right).
\end{equation}
Since $\abs q<L$, this implies $\abs X\le1$ throughout $K_1$.
For $i=2,3$ the points $Y_{ij}$ differ from $W_j$ by $O(t^2)$,
so $\abs X\le1+O(t^2)$ throughout $K$. Write $A=A_1$. Since
$\abs P c_1=Lb$, the definition of $U$ yields
\begin{equation}\label{eq:crude}
 b\le A/L\le b+\ell U/L=t+O(t^2).
\end{equation}

\begin{lemma}\label{lem:cap}
Every point $(LX_0,-b)\in K_1$ of greatest depth satisfies $X_0=O(t)$.
Moreover,
\begin{equation}\label{eq:cap}
 \frac AL\ge t+\frac32t^2-O(t^3).
\end{equation}
\end{lemma}

\begin{proof}
We first estimate the support near the top of $P$. For
$0\le r\le t$ and $\sigma\in\{-1,1\}$ we have
\begin{equation}\label{eq:top}
 \max_K(y-\sigma rX)\le H+O(t^3).
\end{equation}
Indeed, $\lambda_1=y/H$ has absolute value at most one. Denote by
$\lambda_\pm$ the coordinates at $B_\pm$. By \eqref{eq:smallcaps}
each is bounded below by $-Ct^2$ for an absolute $C$. Thus on $K$,
\begin{align*}
 \abs X
 &=\abs{(q/L)\lambda_1+\lambda_+-\lambda_-}\\
 &\le \abs q/L+\lambda_++\lambda_--2\min(\lambda_+,\lambda_-)\\
 &\le 1-y/H+O(t^2).
\end{align*}
It follows that $y-\sigma rX\le H-(1-r/H)(H-y)+O(t^3)$, proving
\eqref{eq:top} since $r<H$ and $y\le H$.

The coefficient vector of the form $z+\sigma rX$ in the original
coordinates has norm $\sqrt{1+(r/L)^2}$. Its range on $K$ therefore
has length at least this norm. By \eqref{eq:top} and Taylor expansion,
there is an absolute $C_0$ such that
\begin{equation}\label{eq:tilt}
 \max_K(z+\sigma rX)\ge T_r,\qquad
 T_r=t+\frac{r^2}{2L^2}-C_0t^3.
\end{equation}
We will use two values of $r$. The first, $r=t/4$, gives
$T_r-r=3t/4+O(t^2)$. The second, $r=t-Mt^2$ for fixed $M>0$,
gives $T_r-r=(M+3/2)t^2+O(t^3)$. In both cases
$r\max_K\abs X\le r+O(t^3)$, so all maximizing points in
\eqref{eq:tilt} have positive depth.

In $(X,z)$ coordinates let $P_-=(X_-,z_-)$ and $P_+=(X_+,z_+)$
be any maximizers for the minus and plus signs, respectively.
For every deepest point $P_0=(X_0,b)$ we have
\begin{equation}\label{eq:order}
 \begin{gathered}
 -1\le X_-\le X_0\le X_+\le1,\\
 z_-\ge T_r+rX_-,\qquad z_+\ge T_r-rX_+.
 \end{gathered}
\end{equation}
In fact, comparison with $P_0$ gives
$r(X_0-X_-)\ge b-z_-\ge0$ and $r(X_+-X_0)\ge b-z_+\ge0$.
This ordering holds simultaneously for all deepest points, including
the endpoints of a segment of greatest depth.

\begin{figure}[tb]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(282,120)(-21,-5)
 \thinlines
 \put(0,96){\line(1,0){240}}
 \qbezier[55](12,65)(72,32)(132,-1)
 \qbezier[55](126,3)(186,36)(246,69)
 \qbezier(72,32)(129,34)(186,36)
 \thicklines
 \qbezier(0,96)(36,64)(72,32)
 \qbezier(72,32)(99,23)(126,14)
 \qbezier(126,14)(156,25)(186,36)
 \qbezier(186,36)(213,66)(240,96)
 \put(72,32){\circle*{4}}
 \put(126,14){\circle*{4}}
 \put(186,36){\circle*{4}}
 \put(0,102){\makebox(0,0)[b]{$(-1,0)$}}
 \put(240,102){\makebox(0,0)[b]{$(1,0)$}}
 \put(72,39){\makebox(0,0)[b]{$P_-$}}
 \put(126,19){\makebox(0,0)[b]{$P_0$}}
 \put(186,43){\makebox(0,0)[b]{$P_+$}}
\end{picture}
\caption{The two polygonal area bounds in the cap, with depth increasing
downwards. The dotted lines support the cap at $P_-$ and $P_+$.
The first bound uses the chord $P_-P_+$, and the second uses the two
segments through $P_0$. The vertical scale is exaggerated.}
\label{fig:cap}
\end{figure}

For points ordered by abscissa, join them in order between $(-1,0)$
and $(1,0)$ as in Figure~\ref{fig:cap}. By convexity the region between
this polygonal line and the base is contained in the scaled cap, whose
area is $A/L$. Equal abscissae contribute intervals of zero length.

\smallskip
\noindent\emph{Locating the deepest points.}
Take $r=t/4$ and put $\Delta=X_+-X_-$. Using just $P_-$ and $P_+$
between the base endpoints, the trapezoid areas and \eqref{eq:order}
give
\begin{equation}\label{eq:two}
 \begin{aligned}
 \frac AL
 &\ge \frac12\bigl[(1+X_+)z_-+(1-X_-)z_+\bigr]\\
 &\ge T_r+\frac12(T_r-r)\Delta+rX_-X_+.
 \end{aligned}
\end{equation}
Now $X_-X_+\ge-\Delta^2/4\ge-\Delta/2$ and $T_r\ge t$ for small $t$.
Thus \eqref{eq:two} gives $A/L\ge t+t\Delta/4$.
Comparing with \eqref{eq:crude} gives
$\Delta=O(t)$. Since $z_\pm\le b=t+O(t^2)$, \eqref{eq:order} gives
$X_-\le Ct$ and $X_+\ge-Ct$ for a uniform $C$. Together with the
bound on $\Delta$ this gives $\abs{X_0}\le C_1t$ for an absolute $C_1$.

\smallskip
\noindent\emph{Estimating the area.}
Fix $M>C_1+1$ and take $r=t-Mt^2$, which is positive for small $t$.
Choose new maximizing points in \eqref{eq:order} and again write
$\Delta=X_+-X_-$. Inserting $P_0$ between these points gives
\begin{equation}\label{eq:three}
 \begin{aligned}
 \frac AL
 &\ge \frac12\bigl[(1+X_0)z_-+\Delta b+(1-X_0)z_+\bigr]\\
 &\ge T_r+\frac12(b-r)\Delta+\frac r2 X_0(X_-+X_+).
 \end{aligned}
\end{equation}
The ordering yields $\abs{X_-+X_+-2X_0}\le\Delta$, whence
\[
 X_0(X_-+X_+)\ge 2X_0^2-\abs{X_0}\Delta.
\]
Since $b\ge t$, we have $b-r\ge Mt^2\ge r\abs{X_0}$. Consequently
\eqref{eq:three} gives $A/L\ge T_r$. Substituting $r=t-Mt^2$ and
$L=\ell+O(t)$ in \eqref{eq:tilt} proves \eqref{eq:cap}.
\end{proof}

\section{Fitting an equilateral triangle and the lower bound}\label{sec:lower}

The base of $P$ extends past the endpoints of a centred segment of
length $2\ell$ by $L-\ell=\ell t/3+O(t^2)$ at either end.
The segments from the base endpoints to a deepest point of the cap
therefore reach depth $t^2/3+O(t^3)$ at $x=\pm\ell$. This depth
determines the translation in the next lemma.

\begin{lemma}\label{lem:fit}
Under \eqref{eq:small}, with the notation of Section~\ref{sec:cap},
\begin{equation}\label{eq:fit}
 d(K)\le \frac b2-\frac{t^2}{6}+O(t^3).
\end{equation}
The same bound holds for the convex hull of $(\pm L_0(t),0)$,
$(0,1-t)$ and $(0,-b)$ whenever $b\ge t$ and $b=t+O(t^2)$.
\end{lemma}

\begin{proof}
Set
\[
 u=\frac{b+t^2/3}{2},\qquad
 E_u=\conv\{(-\ell,-u),(\ell,-u),(0,1-u)\}.
\]
Thus $b-u=u-t^2/3$. In the second assertion take $q=0$, $L=L_0(t)$
and $X_0=0$ in what follows.

We first estimate $\ddir(E_u,K)$. The distance from the top of $E_u$
to $W_1$ is
\[
 \sqrt{(t-u)^2+q^2}=t-u+O(t^3)\le b-u+O(t^3),
\]
since $t-u=t/2+O(t^2)$ and $q=O(t^2)$. For $\sigma=\pm1$ the segment
from $B_\sigma$ to $(LX_0,-b)$ crosses $x=\sigma\ell$ at depth
\[
 b\,\frac{L-\ell}{L(1-\sigma X_0)}
     =\frac{t^2}{3}+O(t^3)
\]
by \eqref{eq:base} and Lemma~\ref{lem:cap}. This bounds the distance
of each base vertex of $E_u$ to $K$ by $u-t^2/3+O(t^3)$.
Convexity of the distance gives $\ddir(E_u,K)\le b-u+O(t^3)$.

For the other direction, $W_1$ belongs to $E_u$ since the horizontal
half-width at height $H$ is $\ell(t-u)>\abs q$. At the base vertex
$(\sigma\ell,-u)$ of $E_u$, the displacement to $B_\sigma$ is
$(\sigma(L-\ell),u)$. Its projection onto the unit tangent
$(-\sigma/2,\sqrt3/2)$ along the sloping side is
$-(L-\ell)/2+\sqrt3\,u/2$, positive and smaller than the side length
for small $t$. Hence the distance to that side is the projection onto
the outward unit normal $(\sigma\sqrt3/2,1/2)$, namely
\[
 \frac{\sqrt3}{2}(L-\ell)+\frac u2=\frac{5t}{12}+O(t^2).
\]
The points $Y_{ij}$ for $i=2,3$ are within $O(t^2)$ of the vertices
of $P$, so their distances to $E_u$ are also at most $5t/12+O(t^2)$.
This is less than $b-u$ for small $t$. Both points in \eqref{eq:ends}
have absolute abscissa at most $\ell(1-2t/3)+O(t^2)<\ell$ and are
at distance $b-u$ from the base of $E_u$. In the case of the kite
the only additional vertex is $(0,-b)$, also at distance $b-u$.
The convex hull bounds now give $\ddir(K,E_u)\le b-u$ in each case.
\end{proof}

\begin{proposition}\label{prop:lower}
There is an absolute constant $C_4>0$ such that every convex body of
minimum width one with $d(K)=\delta>0$ sufficiently small satisfies
\begin{equation}\label{eq:lower}
 C(K)\ge\frac23\delta+\frac{64}{9}\delta^2-C_4\delta^3.
\end{equation}
\end{proposition}

\begin{proof}
We may assume \eqref{eq:small}. Put $\beta=b-t=r_1\ge0$. The
elementary triangle bound \eqref{eq:crude} and Lemma~\ref{lem:cap}
together yield
\begin{equation}\label{eq:max}
 \frac AL\ge t+\max\left\{\beta,\frac32t^2\right\}-O(t^3).
\end{equation}
To evaluate the area of $P$, expand $G$ from $(1-t,1,1)$ in the last
two variables. Its derivatives in these variables are $2/3+O(t)$
along the segment to the actual altitudes, and
$\abs{a_2}+\abs{a_3}=O(t^2)$. By \eqref{eq:base},
\begin{align*}
 \frac{\abs P}{\ell}
 &=\frac{L_0(t)(1-t)}{\ell}-\frac23(a_2+a_3)+O(t^3)\\
 &=1-\frac23t+\frac13t^2-\frac23(a_2+a_3)+O(t^3).
\end{align*}
For $i=2,3$, \eqref{eq:areas} gives
$A_i/\ell\ge(\abs P/\ell)b_i/h_i\ge b_i-O(t^3)$. Moreover,
\[
 b_i-\frac23 a_i=\frac13 b_i+\frac23 r_i\ge0.
\]
Multiplying \eqref{eq:max} by $L/\ell=1+t/3+O(t^2)$ and adding
these estimates gives
\[
 C(K)\ge \frac13t+\frac23t^2+
             \max\left\{\beta,\frac32t^2\right\}-O(t^3).
\]
By \eqref{eq:fit}, $\delta\le (t+\beta)/2-t^2/6+O(t^3)$.
Consequently
\begin{align*}
 C(K)-\frac23\delta
 &\ge\frac79t^2+\max\left\{\beta,\frac32t^2\right\}
                   -\frac13\beta-O(t^3)\\
 &\ge\frac{16}{9}t^2-O(t^3)
  =\frac{64}{9}\delta^2-O(\delta^3).
\end{align*}
Indeed, the function $\max\{\beta,3t^2/2\}-\beta/3$ has its minimum
$t^2$ at $\beta=3t^2/2$, and the last equality uses \eqref{eq:scale}.
\end{proof}

\section{Kites and optimal placements}\label{sec:kites}

We now show that the kites in \eqref{eq:kite} realize the minimizing
value of $\beta$ through second order and that the comparison in
Lemma~\ref{lem:fit} is sharp to the same order. Throughout this section
$H=1-t$ and $L=L_0(t)$.

\subsection{Minimum width and area}

The small root in \eqref{eq:kite-data} is
\[
 m=\frac{1-H^2}{H+\sqrt{H^2-(L^{-2}-1)(1-H^2)}}.
\]
It is smooth near zero and positive for small $t>0$. It is the unique
root near zero since the derivative of $(H+m)^2-1-(m/L)^2$ with
respect to $m$ equals two at $t=m=0$. Expanding
$H+m=\sqrt{1+(m/L)^2}$ gives first $m=t+O(t^2)$ and then
\begin{equation}\label{eq:m}
 m=t+\frac32t^2+O(t^3).
\end{equation}
In particular $t\le m<H$ for small $t>0$.

For a convex polygon the minimum width occurs normal to an edge.
Indeed, between consecutive edge normals and their negatives the two
supporting vertices are fixed. The width is the projection of their
difference onto the rotating unit direction, so its second derivative
with respect to angle is the negative of the positive width. It has
no interior minimum on such an interval.

For each $\sigma=\pm1$ the linear form $y+\sigma Hx/L$ equals $H$
on the upper edge ending at $B_\sigma$, $-H$ at $B_{-\sigma}$ and
$-m$ at the bottom. Similarly $-y+\sigma mx/L$ equals $m$ on the
lower edge ending at $B_\sigma$, $-m$ at $B_{-\sigma}$ and $-H$ at
the top. The corresponding normal widths are
\[
 \frac{2H}{\sqrt{1+(H/L)^2}}=1,\qquad
 \frac{H+m}{\sqrt{1+(m/L)^2}}=1,
\]
by \eqref{eq:kite-data}. Hence $w(K(t))=1$. The two triangles on
the horizontal diagonal give, by \eqref{eq:base} and \eqref{eq:m},
\begin{equation}\label{eq:kitearea}
 C(K(t))=\frac{L(H+m)}{\ell}-1
        =\frac t3+\frac{13}{6}t^2+O(t^3).
\end{equation}

\subsection{The distance to the family of equilateral triangles}

The reflection symmetry of $K(t)$ alone does not determine the
orientation of a closest triangle. We control its rotation using the
two lower edges of the kite.

\begin{lemma}\label{lem:kitedistance}
For $d_t=d(K(t))$ one has
\begin{equation}\label{eq:kitedistance}
 d_t=\frac m2-\frac{t^2}{6}+O(t^3)
     =\frac t2+\frac{7}{12}t^2+O(t^3).
\end{equation}
\end{lemma}

\begin{proof}
The kite assertion in Lemma~\ref{lem:fit} gives
\begin{equation}\label{eq:fitupper}
 2d_t\le m-\frac{t^2}{3}+O(t^3).
\end{equation}
Let $T$ be any closest triangle. Choose a base of $T$ with midpoint
$(p,-u)$, unit tangent $(\cos\theta,\sin\theta)$ and inward unit
normal $(-\sin\theta,\cos\theta)$. We can choose the base and its
orientation so that
\begin{equation}\label{eq:coarse}
 \abs p+\abs u+\abs\theta=O(t).
\end{equation}
Indeed, comparing the three upper vertices of $K(t)$ with those of
$E_0=\conv\{(-\ell,0),(\ell,0),(0,1)\}$ and the bottom vertex with
the base of $E_0$ gives $\dH(K(t),E_0)=O(t)$. Thus
$\epsilon=\dH(T,E_0)=O(t)$. For each vertex $V$ of $E_0$, take the
outward unit radial vector $n$ from the centroid to $V$, and a vertex
$W$ of $T$ maximizing $n\cdot W$. Then
$n\cdot W\ge n\cdot V-\epsilon$. Choose $Z\in E_0$ with
$\abs{W-Z}\le\epsilon$. The angle at $V$ in $E_0$ is $\pi/3$ and
its bisector points along $-n$, so
\[
 \frac{\sqrt3}{2}\abs{V-Z}\le n\cdot(V-Z)\le2\epsilon.
\]
Thus $\abs{V-W}=O(\epsilon)$. The three matched vertices are distinct
for small $t$. Taking the matched lower vertices in left-to-right
order gives \eqref{eq:coarse}, with the angle chosen near zero.

The distance from the bottom vertex of $K(t)$ to the half-plane
containing $T$ above its base yields
\begin{equation}\label{eq:bottom}
 d_t\ge (m-u)\cos\theta-p\sin\theta .
\end{equation}
Set $k=m/L$. The two lower supporting half-planes of the kite are
$-y+\sigma kx\le m$ for $\sigma=\pm1$. Testing the corresponding
base vertex $(p+\sigma\ell\cos\theta,-u+\sigma\ell\sin\theta)$ of $T$
against each gives
\begin{equation}\label{eq:corners}
 d_t\sqrt{1+k^2}\ge
 u-k(L-\ell\cos\theta)+\sigma(kp-\ell\sin\theta).
\end{equation}

By \eqref{eq:coarse} and \eqref{eq:bottom},
$d_t\ge m-u-O(t^2)$. Taking the larger right-hand side in
\eqref{eq:corners} gives
\[
 d_t\ge u+\ell\abs{\sin\theta}-O(t^2),
\]
since $kp=O(t^2)$, $k(L-\ell\cos\theta)=O(t^2)$ and
$d_t(\sqrt{1+k^2}-1)=O(t^3)$. Adding these bounds and applying
\eqref{eq:fitupper} gives absolute constants $C_2,C_3$ such that
\[
 m+\ell\abs{\sin\theta}-C_2t^2
 \le 2d_t\le m-\frac{t^2}{3}+C_3t^3.
\]
It follows that $\theta=O(t^2)$. In particular $p\sin\theta=O(t^3)$,
and \eqref{eq:bottom} improves to $d_t\ge m-u-O(t^3)$.

Averaging \eqref{eq:corners} over the two signs cancels the horizontal
translation. Using \eqref{eq:base} and \eqref{eq:m}, we obtain
\[
 d_t\ge u-k(L-\ell)-O(t^3)=u-\frac{t^2}{3}-O(t^3).
\]
Adding the improved lower bounds and using \eqref{eq:fitupper}
proves the first equality of \eqref{eq:kitedistance}. The second
follows from \eqref{eq:m}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Combining \eqref{eq:kitearea} with Lemma~\ref{lem:kitedistance} gives
\begin{equation}\label{eq:kiteprofile}
 C(K(t))-\frac23d_t
   =\frac{16}{9}t^2+O(t^3)
   =\frac{64}{9}d_t^2+O(d_t^3).
\end{equation}
The vertices vary continuously down to $t=0$, so $K(t)$ extends
continuously in Hausdorff distance to $K(0)=E_0$. By
\eqref{eq:lipschitz}, $d_t$ is continuous with $d_0=0$.
Equation~\eqref{eq:kitedistance} gives $d_{3\delta}>\delta$ for every
sufficiently small $\delta>0$. Hence some $t\in(0,3\delta)$ satisfies
$d_t=\delta$. This kite has minimum width one, so the defining class
for $F(\delta)$ is nonempty.

The lower bound \eqref{eq:lower} of Proposition~\ref{prop:lower}
and the kite expansion \eqref{eq:kiteprofile} give an absolute
$C_5>0$ such that
\[
 \frac23\delta+\frac{64}{9}\delta^2-C_4\delta^3
 \le \frac{F(\delta)}{\ell}
 \le C(K(t))
 \le \frac23\delta+\frac{64}{9}\delta^2+C_5\delta^3 .
\]
Multiplication by $\ell$ proves \eqref{eq:profile} and the assertion
about the kites with $C_*=\ell(C_4+C_5)$.
\end{proof}

\section{Discussion}

The value $b-t=3t^2/2$ at which the two cap area bounds in
\eqref{eq:max} agree explains the choice of the lower vertex of the
kite. Its depth $m$ satisfies $m-t=3t^2/2+O(t^3)$ because the two
lower edges have normal width one. The distance computation also shows
that every closest triangle to the kite has a side making an angle
$O(t^2)$ with the horizontal diagonal. The estimates leave open whether
for each sufficiently small positive $\delta$ there is a kite of the
form \eqref{eq:kite} with $d(K(t))=\delta$ and
$\abs{K(t)}-\ell=F(\delta)$.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}